\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={An effective-conductance bound for the arboreal gas},pdfauthor={Yan Ru Pei},pdfkeywords={arboreal gas, random spanning forest, effective conductance, Kirchhoff's theorem, Rayleigh monotonicity, two-dimensional percolation}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\Ceff}{C_{\mathrm{eff}}}
\newcommand{\Reff}{R_{\mathrm{eff}}}
\newcommand{\con}{\leftrightarrow}
\newcommand{\ncon}{\not\leftrightarrow}
\newcommand{\inn}{\partial^{\mathrm{in}}}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{An effective-conductance bound for the arboreal gas}
\author{Yan Ru Pei\\[0.3em]\small Independent researcher\\\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}\quad
ORCID~\href{https://orcid.org/0000-0002-6999-3691}{0000-0002-6999-3691}}
\date{November 2026\\[0.3em]\small\href{https://doi.org/10.5281/zenodo.24047742}{doi:10.5281/zenodo.24047742}}

\begin{document}
\maketitle

\begin{abstract}
The arboreal gas on a finite graph is the random spanning forest in which a forest $F$ has probability proportional to $\prod_{e\in F}y_e$.
We show that on every finite multigraph, two vertices $u,v$ lie in the same tree with probability at most $1/(1+\Reff(u,v))$, where $\Reff(u,v)$ is the effective resistance between $u$ and $v$ in the electrical network with conductances $y$.
The proof combines the partition representation of the forest, Kirchhoff's formula relating spanning trees to two-component spanning forests, and Rayleigh monotonicity; the constant is sharp.
For a vertex and a ghost vertex joined to every vertex of a discrete torus, the bound is the supersymmetric Mermin--Wagner inequality of Bauerschmidt, Crawford, Helmuth and Swan; here it holds for every pair of vertices on every graph.
On $\Z^2$ with weights at most $\beta$ the bound gives $\Pp(0\con x)\le 8\beta/\ln(2|x|_\infty+1)$ in every finite volume whose boundary lies at distance at least $|x|_\infty$ from the origin and under every boundary condition, and on the two-dimensional torus of side $L\ge8$ the tree of the origin has expected density at most $9/L+16\beta/\ln L$.
Combined with the resampling theorem of Halberstam and Hutchcroft, this gives a proof without supersymmetry that translation-invariant arboreal-gas Gibbs measures on $\Z^2$ have no infinite tree; the supersymmetric method of Bauerschmidt, Crawford, Helmuth and Swan gives the stronger power-law decay.
We also prove an exact identity for the connection of a vertex to a set and a lower bound for the separation of two sets, and show that a conjectured exponential set-to-set bound, supported by exact computations on small graphs, would give power-law decay without supersymmetry.
\end{abstract}

\section{Introduction}\label{sec:intro}

Let $G=(V,E)$ be a finite multigraph (loops and parallel edges allowed) with edge weights $y\in[0,\infty)^E$.
A \emph{forest} is an acyclic set of edges $F\subseteq E$ (loops lie in no forest), and its weight is $w(F)=\prod_{e\in F}y_e$.
The \emph{arboreal gas} is the probability measure
\begin{equation}\label{eq:ag}
\Pp_{G,y}(F)=\frac{w(F)}{Z_G},\qquad Z_G=\sum_{F\ \text{forest}}w(F).
\end{equation}
For vertices $u,v$ we write $u\con v$ when $u$ and $v$ lie in the same tree of $F$.
With constant weight $y\equiv\beta$ this is Bernoulli percolation with parameter $\beta/(1+\beta)$ conditioned to be acyclic, and the $q\to0$ limit of the random-cluster model with $p=\beta q$.

The arboreal gas has none of the structure that drives classical percolation theory: it is not positively associated \cite[\S5.2]{BH}, and on $\Z^d$ it is not known to be stochastically monotone in $\beta$ or in boundary conditions \cite[p.~2]{HH} (on some finite graphs it is not monotone in $\beta$; see Section~\ref{sec:remarks}).
Its phase diagram on $\Z^d$ was settled in two landmark cases by an exact supersymmetric representation, the $\mathbb H^{0|2}$ sigma model: Bauerschmidt, Crawford, Helmuth and Swan proved that on $\Z^2$ connection probabilities decay at least like a power of the distance for every $\beta<\infty$ \cite[Thm.~1.3]{BCHS}, and Bauerschmidt, Crawford and Helmuth proved that for $d\ge3$ and large $\beta$ there is an infinite tree \cite{BCH}.
Halberstam and Hutchcroft \cite{HH} developed a probabilistic theory of the model's Gibbs measures and proved uniqueness of the infinite tree for $d\le4$.
Bauerschmidt and Helmuth asked for ``a probabilistic proof (in terms of forests) that the arboreal gas does not have a phase transition on $\Z^2$'' \cite[\S5.1]{BH}, and Klausen and Kravitz note that ``the only known proofs of nonpercolation for the arboreal gas in the full plane rely on the complicated supersymmetry methods'' \cite[\S5]{KK}.

This note proves an elementary electrical bound that holds on every finite graph and gives such a proof.

\subsection{Main results}\label{sec:main}

The \emph{effective conductance} between $u\neq v$ is
\[
\Ceff(u,v)=\Ceff^G(u,v)=\min\Big\{\sum_{e=ab\in E}y_e\,(f(a)-f(b))^2:\ f:V\to\R,\ f(u)=1,\ f(v)=0\Big\},
\]
and $\Reff(u,v)=1/\Ceff(u,v)\in(0,\infty]$.
For $S\subseteq V$, $G[S]$ is the induced sub-multigraph, and for a forest $F$ and a vertex $x$ we write $S_x(F)$ for the vertex set of the tree of $F$ containing $x$.

\begin{theorem}[Arboreal-gas connection bound]\label{thm:agc}
For every finite multigraph $G$, all weights $y\ge0$ and all vertices $u\neq v$,
\begin{equation}\label{eq:agc}
\Pp_{G,y}(u\con v)\ \le\ \frac{1}{1+\Reff(u,v)}\qquad\text{equivalently}\qquad
\frac{\Pp(u\con v)}{\Pp(u\ncon v)}\le \Ceff(u,v).
\end{equation}
More precisely, the odds have the exact representation
\begin{equation}\label{eq:cluster}
\frac{\Pp(u\con v)}{\Pp(u\ncon v)}=\E\Big[\Ceff^{G[S_u\cup S_v]}(u,v)\ \Big|\ u\ncon v\Big].
\end{equation}
Equality holds in \eqref{eq:agc} if and only if $\Ceff^{G-E(u,v)}(u,v)=0$, where $E(u,v)$ is the set of edges joining $u$ and $v$.
\end{theorem}

For a ghost vertex $g$ joined with weight $h$ to every vertex of a discrete torus with constant weights, \eqref{eq:agc} for the pair $(0,g)$ is the Mermin--Wagner bound $1/\Pp_{\beta,h}(0\con g)\ge1+G_h(0,0)$ of \cite[Thm.~4.2]{BCHS}, where $G_h$ is the massive Green function, so that $G_h(0,0)=\Reff(0,g)$; there $\Pp_{\beta,h}(0\con g)=\langle z_0\rangle_{\beta,h}$ \cite[(4.13)]{BCHS}, \cite[Prop.~A.1]{BCH}, and the proof uses the $\mathbb H^{0|2}$ representation and translation invariance.
Theorem~\ref{thm:agc} extends this bound to all finite multigraphs, pairs of vertices and weights, with a forest proof.

The constant in \eqref{eq:agc} cannot be improved, even on a fixed graph.

\begin{proposition}[Sharpness at low temperature]\label{prop:sharp}
Let $G$ be connected and $w\in(0,\infty)^E$. Then $\Pp_{G,\lambda w}(u\con v)/\Pp_{G,\lambda w}(u\ncon v)\,\big/\,\Ceff^G(u,v;\lambda w)\to1$ as $\lambda\to\infty$.
\end{proposition}

On $\Z^2$ the effective resistance between two points grows logarithmically, and Nash-Williams' inequality makes this uniform in the volume and the boundary condition.
Boundary conditions are recorded, following \cite{HH}, as equivalence relations: for a finite subgraph $H\subseteq\Z^2$ let $\inn H$ be the set of vertices of $H$ incident to an edge of $\Z^2$ not in $H$, and for an equivalence relation $\varphi$ on $\inn H$ let $H/\varphi$ be the multigraph obtained by identifying each class of $\varphi$ to one vertex.
The arboreal gas on $H$ with boundary condition $\varphi$ is the arboreal gas on $H/\varphi$ (cf.\ \cite[\S2.1]{HH}): free boundary conditions identify nothing, wired ones identify all of $\inn H$.
We write $|z|=|z|_\infty$ and $B_n=\{z:|z|\le n\}$.

\begin{theorem}[Two-dimensional decay in every volume]\label{thm:2d}
Let $H\subseteq\Z^2$ be finite, $\varphi$ an equivalence relation on $\inn H$, and $y_e\in[0,\beta]$ for $e\in E(H)$.
Let $0,x\in H$ with $r=|x|\ge1$ and $|w|\ge r$ for every $w\in\inn H$. Then
\[
\Pp_{H/\varphi,y}(0\con x)\ \le\ \frac{1}{1+\ln(2r+1)/(8\beta)}\ \le\ \frac{8\beta}{\ln(2r+1)}.
\]
\end{theorem}

\begin{corollary}[Wired boxes and tori]\label{cor:wired-torus}
Let $y_e\in[0,\beta]$.
\begin{enumerate}
\item[(a)] For the arboreal gas on $B_n$ with wired boundary condition, $\Pp(0\con\inn B_n)\le 8\beta/\ln(2n+1)$.
\item[(b)] For the arboreal gas on the torus $\Lambda_L=(\Z/L\Z)^2$ with $L\ge8$, the tree $T_0$ of the origin satisfies
\[
\frac{\E|T_0|}{L^2}\ \le\ \frac9L+\frac{16\beta}{\ln L}.
\]
\end{enumerate}
\end{corollary}

For constant weights the rate $1/\log L$ in (b) also follows from the Mermin--Wagner bound \cite[Thm.~4.2]{BCHS} with $h=1/|\Lambda_L|$: the tilt $\prod_T(1+h|T|)$ relating the measures with and without the field then lies in $[2,e]$, so $\E_{\beta,0}X\le e\,\E_{\beta,h}X$ for $X\ge0$, and \cite[(4.26)--(4.27)]{BCHS} conclude. The corollary stated there, \cite[Cor.~4.3]{BCHS}, compares the two measures additively and gives $1/\sqrt{\log L}$. Part (b) needs neither supersymmetry nor constant weights.

Finally, the bound passes to infinite volume.
In the axiomatic framework of Halberstam and Hutchcroft \cite[Def.~1]{HH}, a Gibbs measure is a law on forests of $\Z^2$ together with consistent boundary-connectivity data, whose conditional law in every finite $H$ is the arboreal gas on $H/\Phi(H)$.

\begin{corollary}[No infinite tree in the plane]\label{cor:noperc}
Let $\beta\in(0,\infty)$. For every $\beta$-arboreal gas Gibbs measure $\Pp$ on $\Z^2$ in the sense of \cite[Def.~1]{HH}, $\Pp(0\con x)\le 8\beta/\ln(2|x|+1)$ for all $x\neq0$. If $\Pp$ is translation invariant, then $\Pp$-almost surely every tree is finite.
\end{corollary}

The conclusion of Corollary~\ref{cor:noperc} for translation-invariant measures is \cite[Cor.~1.4]{BCHS}, proved there from the power-law bound with free boundary conditions; \cite[Rem.~1]{HH} notes that the supersymmetric proof extends to arbitrary boundary conditions.
The deduction from a two-point bound to the absence of infinite trees is outlined in \cite[Rem.~6]{HH}; what is new here is that the two-point input is supplied without supersymmetry.

\subsection{The idea}\label{sec:idea}

Given the partition of $V$ into the vertex sets of its trees, the arboreal gas is a product of weighted uniform spanning trees on the blocks (Lemma~\ref{lem:partition}).
Fix the outside of a set $S\ni u,v$.
Forests in which $S$ is the tree of $u$ and $v$ contribute $T(G[S])$, the weighted number of spanning trees of $G[S]$; forests in which $S$ is the union of the two trees of $u$ and $v$ contribute $T_2(G[S];u|v)$, the weighted number of spanning two-component forests separating $u$ from $v$.
Kirchhoff's formula $T(H)=\Ceff^H(u,v)\,T_2(H;u|v)$ converts the first sum into the second weighted by $\Ceff^{G[S]}(u,v)$, which is \eqref{eq:cluster}; Rayleigh monotonicity bounds $\Ceff^{G[S]}\le\Ceff^G$.
The two-dimensional statements are then Nash-Williams' inequality applied on annuli.

\subsection{Beyond two points}\label{sec:beyond}

Theorem~\ref{thm:agc} does not extend verbatim to sets: for $k$ disjoint edges $s_it_i$ of weight $y$, $\Pp(\{s_i\}\ncon\{t_i\})=(1+y)^{-k}<1/(1+ky)$.
Section~\ref{sec:sets} proves an exact identity for the event that a vertex $s$ is joined to a set $T$ and a lower bound for the probability that two sets are separated, and states an exponential set-to-set bound, $\Pp(S\ncon T)\ge e^{-\Ceff(S,T)}$, as a conjecture supported by exact computations.
We show (Proposition~\ref{prop:conditional}) that even a weak point-to-set form of it would give power-law decay on $\Z^2$ by a finite-volume multiscale argument, so the gap between Theorem~\ref{thm:2d} and \cite[Thm.~1.3]{BCHS} is the gap between a two-point and a point-to-set electrical bound.

\paragraph{Organization.}
Section~\ref{sec:prelim} collects the electrical and combinatorial facts.
Section~\ref{sec:agc} proves Theorem~\ref{thm:agc} and Proposition~\ref{prop:sharp}.
Section~\ref{sec:2d} proves Theorem~\ref{thm:2d} and Corollary~\ref{cor:wired-torus}, and Section~\ref{sec:infinite} proves Corollary~\ref{cor:noperc}.
Section~\ref{sec:sets} treats connections to sets, and Section~\ref{sec:remarks} collects remarks.

\section{Preliminaries}\label{sec:prelim}

For a finite multigraph $H$ with weights $y$ let $T(H)$ be the weighted number of spanning trees ($T=1$ on one vertex, $T=0$ if $H$ has no spanning tree), and for $u\neq v$ let $T_2(H;u|v)$ be the weighted number of spanning forests of $H$ with exactly two trees, one containing $u$ and the other $v$.

\begin{lemma}[Partition representation]\label{lem:partition}
For a forest $F$ of $G$ let $\pi(F)$ be the partition of $V$ into the vertex sets of its trees. Then $\Pp(\pi(F)=\pi)\propto\prod_{B\in\pi}T(G[B])$, and given $\pi(F)=\pi$ the restrictions of $F$ to the blocks are independent, each distributed as the weighted uniform spanning tree of $G[B]$.
\end{lemma}

\begin{proof}
A forest with vertex partition $\pi$ is exactly a choice of a spanning tree of $G[B]$ for each block $B$, and its weight is the product of the weights of these trees.
\end{proof}

\begin{lemma}[Kirchhoff's formula]\label{lem:kirchhoff}
For every finite multigraph $H$, weights $y\ge0$ and $u\neq v$, $T(H)=\Ceff^H(u,v)\,T_2(H;u|v)$.
\end{lemma}

\begin{proof}
This is Kirchhoff's theorem; see \cite[Ex.~4.30, (4.21)]{LP} for the form $\Ceff=T(H)/T(H/\{u,v\})$. We include a proof covering degenerate weights.
Let $L$ be the weighted Laplacian of $H$ (loops contribute nothing), $R=V(H)\setminus\{u,v\}$, and $L_{(v)}$, $L_{RR}$ the matrices with the indicated rows and columns removed.
Identifying $u$ and $v$ maps the spanning two-component forests of $H$ separating $u$ from $v$ bijectively onto the spanning trees of $H/\{u,v\}$, with the same weights, so the matrix-tree theorem gives $\det L_{(v)}=T(H)$ and $\det L_{RR}=T_2(H;u|v)$.
If $T_2=0$ then $T=0$, since deleting an edge of the $u$--$v$ path of a positive-weight spanning tree would give a positive-weight separating two-component forest.
If $T_2>0$ then $L_{RR}$ is positive definite, the Dirichlet minimum is the Schur complement $s=L_{uu}-L_{uR}L_{RR}^{-1}L_{Ru}=\Ceff^H(u,v)$, and $\det L_{(v)}=\det L_{RR}\cdot s$.
\end{proof}

We use two monotonicity facts for effective conductance: Rayleigh's monotonicity principle \cite[\S2.4, p.~35]{LP} and Nash-Williams' inequality \cite[(2.13), p.~37]{LP}.
\emph{Rayleigh monotonicity}: deleting edges, lowering weights or passing to an induced subgraph containing $u,v$ does not increase $\Ceff(u,v)$, and identifying vertices does not decrease it.
\emph{Nash-Williams' inequality}: if $\Pi_1,\dots,\Pi_k$ are pairwise disjoint edge sets each separating $u$ from $v$, then $\Reff(u,v)\ge\sum_{j}\big(\sum_{e\in\Pi_j}y_e\big)^{-1}$.
Both extend to sets: $\Ceff(S,T)$ is the Dirichlet minimum with $f=1$ on $S$ and $f=0$ on $T$, the conductance between the vertices obtained by identifying $S$ and identifying $T$.

\section{Proof of Theorem~\ref{thm:agc}}\label{sec:agc}

\begin{proof}[Proof of Theorem~\ref{thm:agc}]
Write $Z_c=\sum_{F:u\con v}w(F)$ and $Z_s=\sum_{F:u\ncon v}w(F)$, so that the odds are $Z_c/Z_s$ (and $Z_s\ge1$ since $F=\emptyset$ is separated).
Group forests by $S(F)=S_u(F)\cup S_v(F)$.
A forest with $u\con v$ and $S(F)=S$ is a spanning tree of $G[S]$ together with a forest of $G[V\setminus S]$; a forest with $u\ncon v$ and $S(F)=S$ is a spanning two-component forest of $G[S]$ separating $u$ from $v$ together with a forest of $G[V\setminus S]$.
Hence, with $Z(\cdot)$ the forest sum,
\[
Z_c=\sum_{S\ni u,v}T(G[S])\,Z(G[V\setminus S]),\qquad Z_s=\sum_{S\ni u,v}T_2(G[S];u|v)\,Z(G[V\setminus S]).
\]
By Lemma~\ref{lem:kirchhoff}, $T(G[S])=\Ceff^{G[S]}(u,v)\,T_2(G[S];u|v)$, which gives
\[
Z_c=\sum_{F:u\ncon v}w(F)\,\Ceff^{G[S(F)]}(u,v),
\]
that is, \eqref{eq:cluster}.
Rayleigh monotonicity gives $\Ceff^{G[S]}(u,v)\le\Ceff^G(u,v)$, so $Z_c\le\Ceff^G(u,v)Z_s$, which is \eqref{eq:agc}.

For the equality case, equality forces $\Ceff^{G[S(F)]}=\Ceff^G$ for every separated $F$ of positive weight.
For $F=\emptyset$ we have $S(F)=\{u,v\}$ and $\Ceff^{G[\{u,v\}]}=y(E(u,v))$, while $\Ceff^G=y(E(u,v))+\Ceff^{G-E(u,v)}$ because the direct edges are in parallel with the rest; so equality forces $\Ceff^{G-E(u,v)}(u,v)=0$.
Conversely, if $\Ceff^{G-E(u,v)}(u,v)=0$, every induced subgraph containing $u,v$ satisfies $y(E(u,v))\le\Ceff^{G[S]}\le\Ceff^G=y(E(u,v))$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:sharp}]
Since $\Ceff$ is homogeneous of degree one in the weights, \eqref{eq:cluster} gives
\[
\frac{\Pp_{\lambda w}(u\con v)}{\Pp_{\lambda w}(u\ncon v)\,\Ceff^G(u,v;\lambda w)}=\E_{\lambda w}\Big[\frac{\Ceff^{G[S_u\cup S_v]}(u,v;w)}{\Ceff^G(u,v;w)}\ \Big|\ u\ncon v\Big].
\]
Given $u\ncon v$, a forest has at most $|V|-2$ edges, with equality exactly for the spanning two-component forests separating $u$ from $v$; these exist because $G$ is connected, and for them $S_u\cup S_v=V$.
As $\lambda\to\infty$ the conditional law concentrates on them, and the ratio inside the expectation, which is at most $1$, tends to $1$.
\end{proof}

\section{Two dimensions in finite volume}\label{sec:2d}

\begin{proof}[Proof of Theorem~\ref{thm:2d}]
By Theorem~\ref{thm:agc} applied to $H/\varphi$, it suffices to show $\Reff^{H/\varphi}(0,x)\ge\ln(2r+1)/(8\beta)$.
For $0\le j<r$ let $\Pi_j$ be the set of edges of $H/\varphi$ coming from edges of $H$ between $\{|z|=j\}$ and $\{|z|=j+1\}$.
The endpoint at level $j<r$ of such an edge is not in $\inn H$, so no edge of $\Pi_j$ becomes a loop.
A path from $0$ to $x$ in $H/\varphi$ either never visits $\inn H$, in which case it is a path in $H$ and must step from level $j$ to level $j+1$ for every $j<r$ because $|\cdot|$ changes by at most one along an edge; or it first reaches a vertex of $\inn H$, which has level at least $r$, and crosses every $\Pi_j$ before doing so.
So the $\Pi_j$ are pairwise disjoint $0$--$x$ cutsets, each of total weight at most $\beta(8j+4)$, and Nash-Williams' inequality gives
\[
\Reff^{H/\varphi}(0,x)\ \ge\ \frac1\beta\sum_{j=0}^{r-1}\frac{1}{8j+4}\ =\ \frac{1}{8\beta}\sum_{j=0}^{r-1}\frac{1}{j+\tfrac12}\ \ge\ \frac{1}{8\beta}\int_0^r\frac{dt}{t+\tfrac12}\ =\ \frac{\ln(2r+1)}{8\beta}.\qedhere
\]
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:wired-torus}]
(a) With wired boundary condition all of $\inn B_n=\{|z|=n\}$ is one vertex $g$ of $B_n/\varphi$, and $0\con\inn B_n$ means $0\con g$.
The sets $\Pi_j$, $0\le j<n$, of edges between levels $j$ and $j+1$ are disjoint $0$--$g$ cutsets of total weight at most $\beta(8j+4)$, so Theorem~\ref{thm:agc} and the computation above give the bound.

(b) Let $d$ be the $\ell^\infty$ distance on $\Lambda_L$ and $r=d(0,x)$.
For $j+1\le\lfloor(L-1)/2\rfloor$ the ball of radius $j+1$ does not wrap around the torus, so the edges between distance $j$ and $j+1$ from $0$ form a set $\Pi_j$ of $8j+4$ edges.
With $r'=\min(r,\lfloor(L-1)/2\rfloor)$, the $\Pi_j$ for $j<r'$ are disjoint $0$--$x$ cutsets (distance changes by at most one along an edge), so as in the proof of Theorem~\ref{thm:2d}, $\Pp(0\con x)\le 8\beta/\ln(2r'+1)$.
For $L\ge8$ we have $\lfloor(L-1)/2\rfloor\ge\sqrt L$.
At most $(2\sqrt L+1)^2\le 9L$ vertices have $r\le\sqrt L$; every other vertex has $r'\ge\sqrt L$ and hence $\Pp(0\con x)\le 8\beta/\ln\sqrt L=16\beta/\ln L$.
Summing, $\E|T_0|=\sum_x\Pp(0\con x)\le 9L+16\beta L^2/\ln L$.
\end{proof}

\begin{remark}[Random weights and other graphs]\label{rem:random}
(i) If the weights are random with $\E y_e\le m$ for every $e$ (independence is not needed), then since $\Ceff$ is concave in $y$ (a minimum of linear functions), Jensen's inequality and Theorem~\ref{thm:agc} give $\E_y\Pp_{H/\varphi,y}(0\con x)\le\E_y\Ceff(0,x)\le\Ceff(0,x;m)\le 8m/\ln(2r+1)$ under the hypotheses of Theorem~\ref{thm:2d}; no moment beyond the first is needed.
(ii) The proof of Theorem~\ref{thm:2d} uses only Nash-Williams cutsets around $0$, so on any graph and in any volume $\Pp(0\con x)\le\big(1+\sum_j(\sum_{e\in\Pi_j}y_e)^{-1}\big)^{-1}$ for disjoint $0$--$x$ cutsets $\Pi_j$ of $H/\varphi$; for instance on slabs $\Z^2\times\{0,\dots,k\}$, with $r$ the $\ell^\infty$ distance between the planar coordinates of $0$ and $x$, this gives $\Pp(0\con x)\le 8\beta(k+1)/\ln(2r+1)$.
\end{remark}

\section{Infinite volume}\label{sec:infinite}

We recall the framework of \cite[\S2]{HH} only as far as needed.
An augmented subgraph is a pair $(A,\Phi)$ with $A$ a subgraph of $\Z^2$ and $\Phi(H)$, for each finite $H$, an equivalence relation on $\inn H$, subject to the consistency condition \cite[(Con)]{HH}: in particular, if two vertices of $\inn H$ are joined by a path in $A$ that uses no edge of $H$, they are related by $\Phi(H)$.
A Gibbs measure \cite[Def.~1]{HH} is the law of $A$ under a law of $(A,\Phi)$ such that, for every finite $H$, the conditional law of $A\cap H$ given $A\setminus E(H)$ and $(\Phi(K))_{K\supseteq H}$ is the arboreal gas on $H/\Phi(H)$.
The Gibbs measures are exactly the subsequential weak limits of finite-volume measures with (possibly random) boundary conditions \cite[Prop.~2.1]{HH}; translation-invariant ones exist, for instance as limits of tori \cite[\S1]{HH}.

\begin{proof}[Proof of Corollary~\ref{cor:noperc}]
\emph{Two-point bound.} Fix $x$ with $r=|x|\ge1$ and let $H=B_N$, $N>r$, so every vertex of $\inn H$ has level $N\ge r$.
A path in $A$ from $0$ to $x$ splits into segments in $E(H)$ and excursions outside $E(H)$ between vertices of $\inn H$, whose endpoints are related by $\Phi(H)$; so $0\con x$ in $A$ implies $0\con x$ in $(A\cap H)/\Phi(H)$.
The Gibbs property and Theorem~\ref{thm:2d} give $\Pp(0\con x)\le 8\beta/\ln(2r+1)$.

\emph{At most one infinite tree.} Let $\Pp$ be translation invariant, let $I_\infty$ be the set of vertices in infinite trees and $\mathrm{Tr}(I_\infty)$ the subgraph of $\Z^2$ induced by $I_\infty$.
By \cite[Thm.~1.3]{HH}, $\mathrm{Tr}(I_\infty)$ is almost surely connected, and conditionally on $I_\infty$ the restriction of $A$ to it is the wired uniform spanning forest of $\mathrm{Tr}(I_\infty)$.
A connected subgraph of $\Z^2$ is recurrent, and the wired uniform spanning forest of a connected recurrent graph is a single tree \cite[Thm.~10.22]{LP}, since the traces of two independent random walks on it intersect.
So on $\{I_\infty\neq\emptyset\}$ there is exactly one infinite tree, with vertex set $I_\infty$.

\emph{Density.} Let $\theta=\Pp(0\in I_\infty)$. By the ergodic theorem for the $\Z^2$ action, $|I_\infty\cap B_n|/|B_n|\to D=\E[\1\{0\in I_\infty\}\mid\mathcal I]$ almost surely and in $L^1$, $\mathcal I$ the invariant $\sigma$-field.
Since $\{0\in I_\infty,\ z\in I_\infty\}\subseteq\{0\con z\}$,
\[
\frac1{|B_n|}\sum_{z\in B_n}\Pp(0\con z)\ \ge\ \E\Big[\1\{0\in I_\infty\}\frac{|I_\infty\cap B_n|}{|B_n|}\Big]\ \longrightarrow\ \E[D^2]\ \ge\ \theta^2,
\]
while the left side tends to $0$ by the two-point bound. Hence $\theta=0$ and, by translation invariance, $I_\infty=\emptyset$ almost surely.
\end{proof}

\begin{remark}
Only the two-point bound uses $\beta<\infty$ quantitatively; at $\beta=\infty$ (the uniform spanning tree) it is vacuous, as it must be. The theorem of \cite{HH} also uses $\beta<\infty$.
\end{remark}

\section{Connections to sets}\label{sec:sets}

Fix a vertex $s$ and a set $T\not\ni s$.
For a forest $F$ with $s\ncon T$ (no tree contains $s$ and a vertex of $T$), let $B_s(F)$ be the tree of $s$, let $\mathcal T(F)$ be the set of trees of $F$ meeting $T$, and for vertex sets $X,Y$ let $y(X,Y)$ be the total weight of edges joining $X$ to $Y$.

\begin{proposition}[Point-to-set cluster identity]\label{prop:ps-identity}
\[
\sum_{F:\,s\con T}w(F)\ =\ \sum_{F':\,s\ncon T}w(F')\Big[\prod_{U\in\mathcal T(F')}\big(1+y(U\cap T,B_s(F'))\big)-1\Big].
\]
Equivalently, $\Pp(s\con T)/\Pp(s\ncon T)=\E\big[\prod_{U\in\mathcal T}(1+a_U)-1\ \big|\ s\ncon T\big]$ with $a_U=y(U\cap T,B_s)$. For $T=\{t\}$, $\Pp(s\con t)/\Pp(s\ncon t)=\E[y(t,B_s)\mid s\ncon t]$.
\end{proposition}

\begin{proof}
Let $F$ have $s\con T$ and let $\tau$ be its tree at $s$, rooted at $s$.
Call $x\in T\cap V(\tau)$ \emph{top} if no other vertex of $T$ lies on the path from $x$ to $s$; every vertex of $T$ in $\tau$ lies below a top vertex, and the parent of a top vertex is not in $T$ and not below another top vertex.
Deleting the parent edge $e_x$ of every top vertex $x$ leaves a forest $F'$ in which the tree of $s$ avoids $T$, each top $x$ heads a tree $U_x\in\mathcal T(F')$, and $e_x$ joins $x\in U_x\cap T$ to $B_s(F')$.
Conversely, given $F'$ with $s\ncon T$, a nonempty set of trees $U\in\mathcal T(F')$, and for each chosen $U$ an edge joining a vertex of $U\cap T$ to $B_s(F')$, adding these edges gives a forest with $s\con T$ whose top vertices are exactly the chosen endpoints in $T$, and the decomposition above returns the same data.
This bijection multiplies weights by $\prod_x y_{e_x}$, and summing over the choices gives the product.
\end{proof}

When $t=g$ is a ghost vertex joined with weight $h$ to every other vertex, the last identity reads $\Pp(0\con g)/\Pp(0\ncon g)=\E[h|B_0|\mid 0\ncon g]$, the forest form of the Ward identity \cite[(1.28)]{BCH} combined with \cite[Prop.~A.1]{BCH}.

\begin{proposition}[Boundary conditioning]\label{prop:conditioning}
Let $S,T\subseteq V$ be disjoint, $N=\{S\ncon T\}$ the event that no tree meets both, $E_\partial$ the set of edges between $T$ and $V\setminus T$, $F_0=F\setminus E_\partial$, and $B^0_S$ the set of vertices joined to $S$ in $F_0$. Then, for every value of $F_0$ of positive probability,
\[
\Pp(N\mid F_0)\ \ge\ \prod_{e\in E(B^0_S,T)}(1+y_e)^{-1},\qquad\text{hence}\qquad \Pp(N)\ \ge\ \E\Big[\prod_{e\in E(B^0_S,T)}(1+y_e)^{-1}\Big].
\]
Equality holds in the second bound if $G$ with its loops removed is a forest.
\end{proposition}

\begin{proof}
Since $S\subseteq V\setminus T$ and $F_0$ has no edge between $T$ and $V\setminus T$, $B^0_S\cap T=\emptyset$.
Given $F_0$, the set $D=F\cap E_\partial$ has conditional weight $\prod_{e\in D}y_e$ on the sets with $F_0\cup D$ acyclic, and $N$ holds if and only if $D\cap E(B^0_S,T)=\emptyset$.
Write $D=D'\cup D_B$ with $D_B=D\cap E(B^0_S,T)$ and call $D'$ allowed if $D'\subseteq E_\partial\setminus E(B^0_S,T)$ and $F_0\cup D'$ is acyclic.
The conditional probability of $N$ is $\sum_{D'\text{ allowed}}w(D')$ divided by $\sum_{D'\text{ allowed}}w(D')\sum_{D_B}w(D_B)$, where the inner sum runs over the $D_B$ with $F_0\cup D'\cup D_B$ acyclic and is at most $\prod_{e\in E(B^0_S,T)}(1+y_e)$.
On a forest every subset is acyclic, which gives the equality case.
\end{proof}

Equivalently, given $F_0$ the event $N$ equals the event that no edge of $E(B^0_S,T)$ lies in $F$, and the bound is the finite-energy property $\Pp(e\notin F\mid F\setminus\{e\})\ge1/(1+y_e)$ applied to these edges one at a time.

Proposition~\ref{prop:conditioning} reduces lower bounds on $\Pp(S\ncon T)$ to exponential moments of the weight of the edges joining $T$ to the $S$-cluster of $F\setminus E_\partial$.
The natural conjecture is the following; in it, $\Ceff(S,T)$ is the conductance between $S$ and $T$ each shorted together.

\begin{conjecture}[Exponential set-to-set bound]\label{conj:x}
For every finite multigraph $G$, weights $y\ge0$ and disjoint nonempty $S,T\subseteq V$,
\[
\Pp_{G,y}(S\ncon T)\ \ge\ \E\Big[\prod_{e\in E(B^0_S,T)}(1+y_e)^{-1}\Big]\ \ge\ e^{-\Ceff(S,T)}.
\]
\end{conjecture}

The first inequality is Proposition~\ref{prop:conditioning}; the conjecture is the second.
For $|S|=|T|=1$ the weaker statement $\Pp(u\ncon v)\ge e^{-\Ceff(u,v)}$ follows from Theorem~\ref{thm:agc}, and the disjoint-edges example shows that $e^{-\Ceff}$ cannot be replaced by $1/(1+\Ceff)$ for sets.
We checked the second inequality by exact enumeration on random multigraphs with at most seven vertices and eleven edges and random weights, including weight hill-climbing aimed at violating it (about $1.5\times10^5$ instances); the largest observed ratio $-\ln(\text{middle term})/\Ceff$ was below $0.999$, approached only in the regime of a single weak edge where $\ln(1+y)/y\to1$.
These computations are evidence, not proof.

The next proposition shows what a weak point-to-set form of Conjecture~\ref{conj:x} would give.
For $k\ge0$ let $A_k$ be the subgraph of $\Z^2$ induced by $\{2^k\le|z|\le2^{k+1}\}$, with inner boundary $S_k=\{|z|=2^k\}$ and outer boundary $T_k=\{|z|=2^{k+1}\}$; inside a finite $H\subseteq\Z^2$ we write $A_k$ also for $A_k\cap H$.

\begin{proposition}[Point-to-set decay implies a power law]\label{prop:conditional}
Suppose there is a non-increasing $\psi:[0,\infty)\to(0,1]$ such that for every finite multigraph $G$, weights $y\ge0$, vertex $s$ and set $T\not\ni s$, $\Pp_{G,y}(s\ncon T)\ge\psi(\Ceff^G(s,T))$, and put $\delta=\psi(43\beta)$.
Let $H\subseteq\Z^2$ be finite with $0\in H$ and $y_e\in[0,\beta]$, let $\varphi$ be an equivalence relation on $\inn H$, let $J\ge1$, and suppose every vertex $w$ of $\inn H$ has $|w|>2^J$. Then for every $x\in H$ with $|x|\ge2^J$,
\[
\Pp_{H/\varphi,y}(0\con x)\ \le\ (1-\delta)^{J}.
\]
In particular, if $|w|\ge|x|\ge3$ for every $w\in\inn H$, then $\Pp_{H/\varphi,y}(0\con x)\le(1-\delta)^{-1}|x|^{-c}$ with $c=-\log_2(1-\delta)$.
\end{proposition}

\begin{proof}
Write $F$ for the forest of $H/\varphi$, and for $m\ge0$ let $D_m$ be the event that $0$ is joined to a vertex of $S_m$ by a path of $F$ each of whose edges has an endpoint of level less than $2^m$.
For $m\le J$ such a path stays at levels at most $2^J$, so it avoids $\inn H$ and the identified vertices.
If $0\con x$ with $|x|\ge2^J$, the path from $0$ to $x$ first reaches level $2^J$ at a vertex of $S_J$, so $\{0\con x\}\subseteq D_J$; and $D_{k+1}\subseteq D_k$ for $k<J$, by stopping the path at its first visit to $S_k$.
No edge with an endpoint of level less than $2^k$ lies in $E(A_k)$, so $D_k$ is measurable with respect to $F\setminus E(A_k)$.

Fix $0\le k<J$.
Given $F\setminus E(A_k)$, the forest $F\cap E(A_k)$ is the arboreal gas on $A_k/\Phi$, where $\Phi$ relates two vertices of $S_k\cup T_k$ when they are joined by a path of $F\setminus E(A_k)$ in $H/\varphi$.
No such path joins $S_k$ to $T_k$: the region $\{|z|<2^k\}$ meets neither $\inn H$ nor $\{|z|>2^{k+1}\}$ except through $A_k$, and passing from level $2^k$ to level $2^{k+1}$ inside $\Z^2$ uses an edge of $A_k$.
On $D_k$, the vertices of $S_k$ joined to $0$ outside $E(A_k)$ form one class $s_0$ of $\Phi$, and $T_k=S_{k+1}$ is a union of classes disjoint from $s_0$.
On $D_{k+1}$, follow the witnessing path from $0$ to its first vertex $w$ in $T_k$: its first vertex in $A_k$ lies in $s_0$, and its segments in $E(A_k)$ together with its excursions outside $E(A_k)$, which start and end in $S_k$, show $s_0\con w$ in $(F\cap E(A_k))/\Phi$.
So $\Pp(D_{k+1}\mid F\setminus E(A_k))\le\1_{D_k}\,\Pp_{A_k/\Phi}(s_0\con T_k)$.
The hypothesis gives $\Pp_{A_k/\Phi}(s_0\con T_k)\le1-\psi(\Ceff^{A_k/\Phi}(s_0,T_k))$, and identifying vertices within $S_k$ or within $T_k$ can only increase the conductance, so $\Ceff^{A_k/\Phi}(s_0,T_k)\le\Ceff^{A_k}(S_k,T_k)$ with $A_k$ carrying the weights $y$.
For the potential $f(z)=(k+1)-\log_2|z|$, which is $1$ on $S_k$ and $0$ on $T_k$, the edges between levels $r$ and $r+1$ number $8r+4\le12r$ and have $|f(a)-f(b)|\le1/(r\ln2)$, while edges within a level carry no gradient, so
\[
\Ceff^{A_k}(S_k,T_k)\ \le\ \frac{12\beta}{\ln^22}\sum_{r=2^k}^{2^{k+1}-1}\frac1r\ \le\ \frac{12\beta(1+\ln2)}{\ln^22}\ <\ 43\beta.
\]
Thus $\Pp(D_{k+1})\le(1-\delta)\Pp(D_k)$ for $0\le k<J$, and iterating from $\Pp(D_0)\le1$ gives $\Pp(D_J)\le(1-\delta)^J$.
For the last statement take $J=\lceil\log_2|x|\rceil-1\ge1$, so that $2^J<|x|\le2^{J+1}$ and every vertex of $\inn H$ has level at least $|x|>2^J$; then $(1-\delta)^J\le(1-\delta)^{-1}(1-\delta)^{\log_2|x|}=(1-\delta)^{-1}|x|^{-c}$.
\end{proof}

By Theorem~\ref{thm:agc}, the hypothesis of Proposition~\ref{prop:conditional} holds for singletons $T=\{t\}$ with $\psi(\gamma)=1/(1+\gamma)$; it is the passage from one target vertex to a set of them that is open.
Conjecture~\ref{conj:x} with $S=\{s\}$ would give the hypothesis with $\psi(\gamma)=e^{-\gamma}$, and hence decay with exponent $c\ge e^{-43\beta}/\ln2$; \cite[Thm.~1.3]{BCHS} gives a power law with an unspecified exponent, and the conjectured truth is exponential decay at every $\beta$ \cite[Conj.~1.7]{BCHS}.

\section{Remarks}\label{sec:remarks}

\paragraph{Monotonicity.}
Bauerschmidt and Helmuth observe that negative correlation of the arboreal gas for all weights, a conjecture going back to Kahn \cite{Kahn} and Grimmett--Winkler \cite{GW}, is equivalent to all connection probabilities being nondecreasing in all weights \cite[\S5.2]{BH}; the best known constant in the negative-correlation inequality is $4/3$ \cite[Thm.~27]{LL}.
Theorem~\ref{thm:agc} is an upper bound of a different kind: it compares the connection odds with the electrical conductance, and it holds on every graph without any monotonicity input.
Stochastic monotonicity in $\beta$ itself fails on finite graphs. Let $G$ be $K_{2,5}$ with an edge $e$ joining its two vertices of degree five (the graph of \cite[Fig.~2]{TZ} without its pendant edge). Then $\Pp_\beta(e\in F)$ attains its maximum $0.28800\ldots$ at $\beta=2+\sqrt5$ and decreases to its limit $2/7$ as $\beta\to\infty$. At large $\beta$, $\Pp_\beta(e\in F)=\Pp_{\mathrm{UST}}(e)+\kappa\beta^{-1}\big(\Pp_{\mathrm{2UF}}(e)-\Pp_{\mathrm{UST}}(e)\big)+O(\beta^{-2})$ with $\kappa>0$, where $\mathrm{2UF}$ is the uniform two-component spanning forest, and here $\Pp_{\mathrm{2UF}}(e)=5/17>2/7=\Pp_{\mathrm{UST}}(e)$; Tang and Zhang observe the same inequality on their graph \cite[Rem.~3.2]{TZ}.

\paragraph{Relation to the supersymmetric method.}
In \cite{BCHS} the connection probability is $\Pp(0\con j)=\E[e^{t_j}]$ for a real random field $t$ pinned at the origin (the horospherical coordinate of the $\mathbb H^{2|4}$ model), whose law is a probability measure and conditionally on which the model is an electrical network with conductances $\beta_{ij}e^{t_i+t_j}$; exact Ward identities and a test-function tilt of $t$ then give the power law \cite[\S2.6, \S4.1]{BCHS}.
The argument here uses only the forest side of this picture, the partition representation and Kirchhoff's formula, and it yields the first-moment-type bound \eqref{eq:agc} in place of the exponential-in-resistance bound that the tilt provides.
Theorem~\ref{thm:agc} contains the Mermin--Wagner input of \cite[Thm.~4.2]{BCHS} as its ghost case, so on this point the supersymmetric bound is an electrical inequality. Proposition~\ref{prop:conditional} isolates the point-to-set estimate that would close the gap to the power law.

\end{document}